\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Oscillatory integrals do not decay faster than tau\string^(-n/2) at critical points of the phase},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal D}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}
\newcommand{\cL}{\mathcal L}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fr}{\mathfrak r}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fm}{\mathfrak m}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\im}{Im}

\title{Oscillatory integrals do not decay faster than \(\tau^{-n/2}\)\\ at critical points of the phase}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(g\) be a real smooth function near \(x_0\in\RR^n\) with \(\nabla g(x_0)=0\). We prove that in every neighbourhood of \(x_0\) there is a test function \(\varphi\) for which \(\tau^{n/2}\int e^{i\tau g}\varphi\,dx\) does not converge to \(0\) for \(\tau\to\infty\). At a nondegenerate critical point the integrals are \(O(\tau^{-n/2})\). So a degenerate critical point never makes all of them smaller. For real analytic \(g\) the theorem says that the singular index at a critical point is not negative, as Arnold, Gusein-Zade and Varchenko expected; that the integrals are not all rapidly decreasing was conjectured by Palamodov and proved by Jeddi. For polynomials with an isolated critical point in \(\CC^n\) our proof uses the mixed Hodge structure on the vanishing cohomology. A smooth function is compared with such polynomials near a formal curve of critical points, which exists by the real Nullstellensatz for formal power series. The comparison uses asymptotic expansions that are uniform in semialgebraic families. The theorem implies that a smooth map \(f\) between open subsets of Euclidean spaces is a submersion if \(u\mapsto u\circ f\) extends to a continuous map on all distributions.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Results}

Let \(X\subseteq\RR^n\) be open, let \(g\in C^\infty(X)\) be real, and let \(\nabla g(x_0)=0\). For \(\varphi\in C_c^\infty(X)\) let
\[
I_\varphi(\tau)=\int e^{i\tau g(x)}\varphi(x)\,dx .
\]
If \(\nabla g\ne0\) on \(\supp\varphi\), then \(I_\varphi(\tau)\) decreases for \(\tau\to\infty\) faster than every power of \(\tau\). If \(x_0\) is a nondegenerate critical point, then \(I_\varphi(\tau)=O(\tau^{-n/2})\) for all \(\varphi\) with support near \(x_0\), and \(\tau^{n/2}|I_\varphi(\tau)|\) has a limit different from \(0\) if \(\varphi(x_0)\ne0\). One expects that a degenerate critical point does not make the decrease faster. But the integrals are not integrals of positive functions, and the contributions of different parts of the level sets of \(g\) can cancel each other in part. We show that this never makes all integrals \(o(\tau^{-n/2})\).

\begin{theorem}\label{thm:main}
Let \(g\) be a real smooth function near \(x_0\in\RR^n\) with \(\nabla g(x_0)=0\). In every neighbourhood of \(x_0\) there is a test function \(\varphi\) such that \(\tau^{n/2}I_\varphi(\tau)\) does not converge to \(0\) for \(\tau\to\infty\). So \(\tau^NI_\varphi(\tau)\) is not bounded if \(N>\frac n2\).
\end{theorem}

For phases near \(g\) such a statement is easy. By Plancherel's formula the integral of \(\bigl|\int e^{i\tau(g(x)-\langle\eta,x\rangle)}\varphi(x)\,dx\bigr|^2\) over all \(\eta\in\RR^n\) is \((2\pi/\tau)^n\int|\varphi|^2dx\). So if \(\varphi\ne0\) has its support near \(x_0\), then for every large \(\tau\) there is a small \(\eta\) for which the integral over \(x\) is at least \(c\,\tau^{-n/2}\) in absolute value. The difficulty in Theorem~\ref{thm:main} is that the critical point is fixed.

In Theorem~\ref{thm:main} the critical point need not be isolated, and the Taylor series of \(g\) at \(x_0\) can be \(0\). In such cases we prove more. Let \(\cO\) be the ring of the formal power series in \(x-x_0\) with real coefficients, and let \(\fa\) be the ideal that is generated by the Taylor series of \(\partial_1g,\dots,\partial_ng\) at \(x_0\). The \emph{real radical} \(\fr\) of \(\fa\) is the set of all \(u\in\cO\) for which there are \(k\ge1\) and \(b_1,\dots,b_r\in\cO\) with \(u^{2k}+b_1^2+\dots+b_r^2\in\fa\). It is an ideal \cite[Proposition~1.3]{Ris76}, and \(\fr\ne\cO\) because \(\nabla g(x_0)=0\). We can think of \(\cO/\fr\) as the ring of the functions on the set of the real formal zeros of \(\nabla g\).

\begin{theorem}\label{thm:dimension}
Let \(d\) be the dimension of the ring \(\cO/\fr\), and let \(N>\frac{n-d}2\). In every neighbourhood of \(x_0\) there is a test function \(\varphi\) such that \(\tau^NI_\varphi(\tau)\) is not bounded for \(\tau\to\infty\).
\end{theorem}

For example, suppose that every neighbourhood of \(x_0\) contains a manifold of dimension \(k\) that consists of critical points of \(g\). If \(x_1\) belongs to such a manifold, then the ideal \(\fa\) at \(x_1\) is contained in the ideal of the manifold, which is a real prime ideal. So \(d\ge k\) at \(x_1\), and hence the conclusion of Theorem~\ref{thm:dimension} is true at \(x_0\) for all \(N>\frac{n-k}2\). For \(g(x)=x_1^2+\dots+x_{n-k}^2\) this number is the best one. If \(d\ge1\), then it is possible that \(\tau^{(n-d)/2}I_\varphi(\tau)\) converges to \(0\) for all \(\varphi\). An example is \(g(x)=x_1^2+e^{-1/x_2^2}\) with \(n=2\) and \(d=1\). Iosevich and Sawyer proved that the integrals are \(O(\tau^{-1/2}(\log\tau)^{-1/2})\), and Kamimoto and Nose found the limits \cite[Theorem~1.1]{KaNo17}.

\subsection{What was known}

If \(g\) is real analytic, then the integrals have asymptotic expansions in terms \(e^{i\tau g(x_0)}\tau^\alpha(\log\tau)^k\) if \(\supp\varphi\) is close to \(x_0\). Let \(\alpha_0\) be the largest exponent \(\alpha\) that occurs, for arbitrarily small neighbourhoods of \(x_0\) and all \(\varphi\). The number \(\alpha_0+\frac n2\) is called the \emph{singular index} of \(g\) at \(x_0\) \cite[p.~184]{AGV88}. Theorem~\ref{thm:main} says that it is not negative. Arnold, Gusein-Zade and Varchenko write that this is true for \(n\le2\), that it can be proved for \(n=3\), and that it seems to be always true \cite[p.~195]{AGV88}. For complex integrals near an isolated critical point, where the largest exponent is taken over all cycles, it follows from the symmetry of the exponents \cite[p.~384]{AGV88}; the largest exponent of the real integrals can be smaller \cite[p.~359]{AGV88}. Palamodov conjectured that at a critical point of a real analytic function that is not constant the integrals are not all rapidly decreasing. He writes that he does not know any lower estimate for the set of the exponents that occur, but that there must apparently be one \cite[p.~235]{Pal86}. Jeddi proved his conjecture \cite{Jed02}; we know this paper only from its abstract, from a review and from \cite{Bar03}. For isolated critical points Barlet described all terms of the expansions by a cycle in the Milnor fibre that belongs to \(\RR^n\) \cite{Bar03}. We know no earlier proof that the singular index is not negative, and no earlier result of this kind for smooth functions. If the set of the critical points of a real analytic function \(g\) has the dimension \(k\) at \(x_0\), then by the example after Theorem~\ref{thm:dimension} the singular index is even at least \(\frac k2\).

In our book \cite{Dist26} the real analytic case of Theorem~\ref{thm:main} is in Section~9.2. For smooth functions Section~8.1 of the book has elementary proofs of weaker results: the functions \(\tau^NI_\varphi(\tau)\) are not all bounded if \(N>n\), and also if \(N>\frac n2\) and one of the following is true: \(n\le2\); \(g\) has a local extremum at \(x_0\); \(x_0\) is an isolated critical point with an index different from \(0\); the rank of \(g''(x_0)\) is at least \(n-2\).

\subsection{Pull-back of distributions}

Let \(f:X\to Y\) be a smooth map between open sets \(X\subseteq\RR^n\) and \(Y\subseteq\RR^m\). If \(f\) is a submersion, that is, if \(f'(x)\) is surjective for all \(x\), then the map \(u\mapsto u\circ f\) on \(C^\infty(Y)\) has a unique continuous extension \(f^*:\cD'(Y)\to\cD'(X)\) \cite[Theorem~6.1.2]{HorI}. H\"ormander showed that if such an extension exists, then \(f\) is open, and \(f'(x)\) is surjective for all \(x\) in a dense open set \cite[Theorem~6.1.1 and p.~134]{HorI}. Theorem~\ref{thm:main} gives the full converse.

\begin{theorem}\label{thm:pullback}
Suppose that \textup{(a)} or \textup{(b)} is true.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have \(u_j\circ f\to0\) in \(\cD'(X)\) for every sequence of functions \(u_j\in C_c^\infty(Y)\) with \(u_j\to0\) in \(\cD'(Y)\).
\item There is an integer \(k\ge\frac n2\) such that for all \(\varphi\in C_c^\infty(X)\) the image of the measure \(\varphi\,dx\) under \(f\) has a density with continuous derivatives of order~\(k\).
\end{enumerate}
Then \(f\) is a submersion.
\end{theorem}

The hypothesis (a) is that of \cite[Theorem~6.1.1]{HorI}. It is satisfied if \(u\mapsto u\circ f\) on \(C_c^\infty(Y)\) extends to a linear map from \(\cD'(Y)\) to \(\cD'(X)\) that is continuous for the weak or for the strong topologies. For real analytic maps \(f\) the theorem with (a) also follows from the theorem of Jeddi. The simplest example is \(f(x)=x^3\) on \(\RR\). The functions \(u_j(y)=j^{1/3}\rho(jy)\) with \(\rho\in C_c^\infty(\RR)\), \(\rho\ge0\), \(\rho(0)>0\), converge to \(0\) in \(\cD'(\RR)\), but \(u_j(x^3)\) converges to \(\int\rho(x^3)\,dx\cdot\delta\).

\subsection{The idea of the proof}

Suppose first that \(x_0=0\) and \(|\nabla g(x)|\ge c|x|^L\) near \(0\). Then we can replace \(g\) by a Taylor polynomial \(p\) of high degree. This changes the integrals with the amplitudes \(h(x)\chi(x)\), where \(h\) is a polynomial and \(\chi\) is a cutoff function, only by \(O(\tau^{-n})\). Up to small errors the integrals with the phase \(p\) are Laplace transforms of integrals over a class \(\gamma\) in the homology of the Milnor fibre of \(p\). The exponents that occur are determined by \(\gamma\) and by the expansions of holomorphic forms. If all integrals were \(o(\tau^{-n/2})\), then only large exponents would occur, and \(\gamma\) would be orthogonal to certain parts of the Hodge filtration on the vanishing cohomology. The filtration has a symmetry under complex conjugation, and \(\gamma\) is an integral class. So \(\gamma\) would be \(0\). But this is not true, as we see if we add \(i\lambda|x|^2\) to the phase. This is Proposition~\ref{prop:onepolynomial}.

In general the set of the critical points of \(g\) near \(x_0\) can be very irregular, and we use test functions that depend on \(\tau\). By the theorem of Banach and Steinhaus, if \(\tau^NI_\varphi(\tau)\), \(\tau\ge1\), is bounded for all test functions \(\varphi\) with support in a closed ball \(K\subset X\) with the centre \(x_0\), then there are \(k_0\) and \(C\) with
\begin{equation}\label{e:uniform}
|I_\varphi(\tau)|\le C\,\tau^{-N}\|\varphi\|_{k_0}\qquad(\tau\ge1,\ \supp\varphi\subseteq K),
\end{equation}
where \(\|\varphi\|_k\) is the sum of the suprema of \(|\partial^\alpha\varphi|\) with \(|\alpha|\le k\). The real Nullstellensatz for formal power series, which is due to Merrien \cite{Mer73}, gives a curve \(\xi(s)\) with \(\xi(0)=x_0\) along which \(\nabla g\) vanishes of infinite order for \(s\to0\), such that up to errors \(O(s^\infty)\) the critical points of \(g\) near \(\xi(s)\) form a manifold, and all constants in the estimates are powers of \(s\). We take \(\tau=s^{-a}\) with a large number \(a\). Then the powers of \(s\) are negligible in comparison with powers of \(\tau\), but errors \(O(s^\infty)\) are still negligible in comparison with powers of \(\tau^{-1}\). In this way we get polynomials \(p_s\) with a critical point of constant multiplicity for which the coefficients of all slowly decreasing terms are \(O(s^\infty)\). These coefficients are functions of moderate growth on the space of the polynomials, and they are never all \(0\). With \L ojasiewicz's inequality we see that this is a contradiction.

The letters \(C\) and \(c>0\) stand for numbers that can change from line to line.

\section{Polynomials with an isolated critical point}\label{sec:polynomial}

Let \(m\ge2\), and let \(p\) be a polynomial in \(w=(w_1,\dots,w_m)\) with complex coefficients and \(p(0)=0\), for which \(0\) is an isolated zero of \(\nabla p\) in \(\CC^m\). Let \(\nu\) be the multiplicity of this zero, that is, the dimension of the algebra of the convergent power series modulo \(\partial_1p,\dots,\partial_mp\), and let \(\fm\) be the ideal of the convergent power series that vanish at \(0\). The powers of the maximal ideal of a local algebra of the dimension \(\nu\) decrease strictly until they are \(0\). So \(\fm^\nu\subseteq(\partial_1p,\dots,\partial_mp)\).

Let \(D\) be an open ball in \(\CC^m\) with the centre \(0\), and let \(\eta>0\). We say that \((D,\eta)\) is a \emph{good pair} for \(p\) if \(0\) is the only critical point of \(p\) in \(\overline D\), if the sets \(p=t\) with \(|t|\le\eta\) intersect the sphere \(\partial D\) transversally, and if the set \(\cT=\{w\in D:|p(w)|<\eta\}\) is contractible. If \(D\) is small and if \(\eta\) is small, depending on \(D\), then this is so \cite{Mil68}, \cite[pp.~32--33]{AGV88}. For a good pair the sets \(X_t=\{w\in D:p(w)=t\}\), \(0<|t|<\eta\), are the fibres of a locally trivial fibration. Their homology does not depend on the good pair: if \(D'\subset D\) is the ball of another one and \(t\) is small, then \(p\) has no critical points in \(\overline D\setminus D'\), so \(H_m(\cT,X_t)\) is the same group for \(D\) and for \(D'\) by excision, and since \(\cT\) is contractible, this group is \(H_{m-1}(X_t)\).

Let \(\gamma(t)\in H_{m-1}(X_t,\CC)\) be a family of classes that is locally constant in \(t\), and let \(h\) be holomorphic near \(\overline D\). We write \(dw=dw_1\wedge\dots\wedge dw_m\). Then
\begin{equation}\label{e:expansion}
\int_{\gamma(t)}\frac{h\,dw}{dp}=\sum_{\alpha,j}a^h_{\alpha,j}(p,\gamma)\,t^\alpha(\log t)^j\qquad(0<|t|<\eta) .
\end{equation}
Here \(\alpha>-1\) and \(0\le j<\nu\), and the numbers \(e^{2\pi i\alpha}\) are eigenvalues of the monodromy, which are roots of unity \cite{Mal74}, \cite[Theorem~10.8]{AGV88}. We call the exponents \(\alpha\le\frac m2-1\) \emph{slow}.

Now let the coefficients of \(p\) be real. Let \(\omega\) be a continuously differentiable function on \(\RR^m\) with \(0\le\omega\le1\), \(\omega=0\) near \(0\) and \(\omega(y)=1\) for \(|y|\ge\frac12\). For small \(\varrho,\sigma>0\) let
\begin{equation}\label{e:chain}
\Phi(y)=y+i\sigma\,\omega(y/\varrho)\,\nabla p(y),\qquad\Gamma=\Phi(\{y\in\RR^m:|y|\le\varrho\}) .
\end{equation}
Since \(\nabla p(y)\) is real, Taylor's formula gives \(\im p(\Phi(y))\ge\frac12\sigma\,\omega(y/\varrho)\,|\nabla p(y)|^2\). So \(\im p\ge0\) on the chain \(\Gamma\), and \(\im p\ge c_1\) on \(\partial\Gamma\) with some \(c_1>0\). We may assume that \(\Gamma\subset\cT\). Since \(\cT\) is contractible and \(p\) is a fibration over the contractible set \(\{|t|<\eta,\ \im t\ge c_1\}\), we have
\begin{equation}\label{e:relative}
H_m\bigl(\cT,\cT\cap\{\im p\ge c_1\};\ZZ\bigr)\cong H_{m-1}(X_{ic_1},\ZZ) .
\end{equation}
Let \(\gamma_p(ic_1)\) be the image of the class of \(\Gamma\), and let \(\gamma_p\) be the family that we get from it by continuation, beginning with \(\arg t=\frac\pi2\). It does not depend on the choices, because two choices of \(\omega\), \(\sigma\) and \(\varrho\) can be connected by a continuous family for which \(\im p\) has a positive lower bound on \(\partial\Gamma\). Up to complex conjugation this is the cycle that Barlet uses \cite[pp.~189--191]{Bar03}.

\begin{proposition}\label{prop:onepolynomial}
Let \(p\) be as above with real coefficients. There are a slow exponent \(\alpha\), a number \(j\) and a monomial \(h\) whose degree is less than \(m(\nu+1)\) with \(a^h_{\alpha,j}(p,\gamma_p)\ne0\).
\end{proposition}

\begin{proof}
(1) \emph{Only finitely many monomials.} Let \(k\ge0\) and \(h\in\fm^{k(\nu+1)}\). We show that in \eqref{e:expansion} only exponents \(\alpha>k-1\) occur, for every \(\gamma\). For \(k=0\) this is known. For \(k\ge1\) we have \(h\in\fm^{(k-1)(\nu+1)+1}\cdot(\partial_1p,\dots,\partial_mp)\). So \(h\,dw=dp\wedge\zeta\) with a form \(\zeta\) whose coefficients belong to \(\fm^{(k-1)(\nu+1)+1}\). The left side of \eqref{e:expansion} is the integral of \(\zeta\) over \(\gamma(t)\). It tends to \(0\) for \(t\to0\), because the classes can be represented by cycles of bounded volume that shrink to \(0\) \cite[p.~293]{AGV88}, and its derivative is the integral of \(d\zeta/dp\), where \(d\zeta=h_1\,dw\) with \(h_1\in\fm^{(k-1)(\nu+1)}\). So the statement follows by induction. If \(k\ge\frac m2\), then the exponents \(\alpha>k-1\) are not slow. Therefore, if there are no slow terms for all monomials \(h\) of degree less than \(m(\nu+1)\), then there are none for all holomorphic \(h\). We suppose this for \(\gamma=\gamma_p\) and derive a contradiction.

(2) \emph{Then \(\gamma_p=0\).} Let \(V=H^{m-1}(X_t,\CC)\), let \(M\) be the monodromy operator on \(V\), and let \(V_\mu\) be its generalized eigenspaces. Let \(Q\) be the set of all \(v\in V\) with \(\langle M^jv,\gamma_p\rangle=0\) for all \(j\in\ZZ\). It is invariant under \(M\), and it is invariant under complex conjugation, because \(\gamma_p\) and \(M\) are defined over \(\ZZ\). By a theorem of Varchenko \cite{Var82}, in the form of Scherk and Steenbrink \cite{ScSt85}, \(V\) has a mixed Hodge structure with the following properties. The weight filtration is that of the nilpotent operator \(\log M_u\), where \(M_u\) is the unipotent part of \(M\), with the centre \(m-1\) on the sum of all \(V_\mu\) with \(\mu\ne1\) and with the centre \(m\) on \(V_1\) \cite[Section~6]{ScSt85}. The space \(F^aV_\mu\) of the Hodge filtration is, up to an invertible polynomial in \(\log M_u\), the space of the coefficients in \(V_\mu\) with which the expansions of the forms \(h\,dw/dp\) can begin at the exponent \(\alpha=\alpha(a,\mu)\); see \cite[(4.5) and Sections~5 and~6]{ScSt85} and \cite[(2.6.3)]{SaM89}. This is the number with \(e^{-2\pi i\alpha}=\mu\) and \(m-2-a<\alpha\le m-1-a\). So \(F^aV_\mu\subseteq Q\) if \(\alpha(a,\mu)\) is slow. Now consider a part of the graded space of type \((a,b)\) in \(V_\mu\) whose weight \(a+b\) is at least the centre. If \(\mu\ne1\), then \(\alpha(a,\mu)+\alpha(b,\bar\mu)\) is an integer less than \(2m-2-(a+b)\le m-1\). If \(\mu=1\), then it is \(2m-2-(a+b)\le m-2\). In both cases one of the two exponents is slow. So \(F^aV_\mu\subseteq Q\) or \(F^bV_{\bar\mu}\subseteq Q\), and since \(Q\) is invariant under conjugation, this part is contained in the image of \(Q\). The parts of smaller weight are images of these under powers of \(\log M_u\). Hence \(Q=V\) and \(\gamma_p=0\).

(3) \emph{But \(\gamma_p\ne0\).} Otherwise \(\Gamma\) is homologous to a chain \(\Gamma'\) in the set \(\im p\ge c_1\) with the same boundary. Let \(\lambda>0\) be small and \(p_\lambda(w)=p(w)+i\lambda\,(w_1^2+\dots+w_m^2)\). Then the integral of \(e^{i\tau p_\lambda}dw\) over \(\Gamma\) is equal to the one over \(\Gamma'\), and this is \(O(e^{-c_1\tau/2})\). On \(\Gamma\) we have \(\im p_\lambda>0\) except at \(0\). So the integral over \(\Gamma\) multiplied by \(\tau^{m/2}\) converges for \(\tau\to\infty\) to
\[
\int_{\RR^m}e^{i\langle p_\lambda''(0)y,y\rangle/2}\,dy=(2\pi)^{m/2}\det\bigl(-ip_\lambda''(0)\bigr)^{-1/2}\ne0
\]
\cite[Section~3.4]{HorI}. This is a contradiction.
\end{proof}

\section{Families of polynomials}\label{sec:families}

\subsection{Critical points of constant multiplicity}

Let \(m\ge2\) and \(l\ge1\), and let \(\beta\) be a homogeneous polynomial of degree \(l+1\) in \(m\) variables with real coefficients. Let \(\cP\) be the set of all polynomials
\[
p(w)=\sum_{2\le|\kappa|\le l}p_\kappa w^\kappa+\beta(w),\qquad p_\kappa\in\CC ,
\]
and let \(\cP(\RR)\) be the subset of those with real \(p_\kappa\). We identify \(\cP\) with \(\CC^M\) and write \(|p|\) for the norm of the vector \((p_\kappa)\). Let \(\nu(p)\le\infty\) be the multiplicity of the zero \(0\) of \(\nabla p\). We have \(\nu(p)\ge k\) if and only if the algebra of the polynomials modulo \(\partial_1p,\dots,\partial_mp\) and all monomials of degree \(k\) has at least the dimension \(k\). So the set \(\{\nu\ge k\}\) is defined by polynomials in the \(p_\kappa\) with real coefficients.

We fix a number \(\nu_0<\infty\). Let \(\Sigma=\{p\in\cP:\nu(p)=\nu_0\}\) and \(\Sigma(\RR)=\Sigma\cap\cP(\RR)\), and let \(F\) and \(S\) be vectors of real polynomials in the \(p_\kappa\) with \(\{F=0\}=\{\nu\ge\nu_0\}\) and \(\{S=0\}=\{\nu\ge\nu_0+1\}\). For \(p\in\Sigma\) let
\[
[p]=1+|p|+|S(p)|^{-1} .
\]
We say that a real function \(f\) on \(\Sigma\) or on \(\Sigma(\RR)\) is \emph{tempered} if \(|f(p)|\le C[p]^C\) with some \(C\). The sets \(\{p\in\Sigma:[p]\le R\}\) are compact, and a semialgebraic function of one variable \(R\) is \(O(R^C)\) for \(R\to\infty\) \cite[Theorem~A.2.5]{HorII}. If we apply this to the supremum of \(|f|\) over the set \([p]\le R\), we see that
\begin{equation}\label{e:tempered}
\text{every locally bounded semialgebraic function on \(\Sigma\) or \(\Sigma(\RR)\) is tempered.}
\end{equation}

We also use Hardt's theorem \cite{Har80}, \cite[Theorem~4.1]{Cos02}. Let \(E_\lambda\), \(\lambda\in\Lambda\), be a semialgebraic family of subsets of \(\RR^k\), with finitely many semialgebraic families of subsets \(E'_\lambda\subseteq E_\lambda\). Then \(\Lambda\) is a finite union of connected semialgebraic sets \(\Lambda_i\) such that over each \(\Lambda_i\) the sets \(E_\lambda\) with their subsets \(E'_\lambda\) are images of one fixed set with its subsets under homeomorphisms that depend semialgebraically on \(\lambda\). So a semialgebraic chain in one of the sets \(E_\lambda\) gives chains in all others with \(\lambda\in\Lambda_i\). If all \(E_\lambda\) are contained in one ball, then
\begin{equation}\label{e:volumes}
\text{the volumes of these chains are bounded by a number that does not depend on \(\lambda\).}
\end{equation}
For at every regular point of a \(q\)-dimensional set in \(\RR^k\) one of the projections to \(q\) of the \(k\) coordinates has a Jacobian that is at least \(c\), and the number of points in the finite fibres of these projections is bounded, again by Hardt's theorem.

\begin{lemma}\label{lem:geometry}
There are functions \(\rho,\eta:\Sigma\to(0,1]\) and \(T:\Sigma\to[1,\infty)\) such that \(\rho\) and \(\eta\) are semialgebraic, \(1/\rho\), \(1/\eta\) and \(T\) are tempered, and the following is true for all \(p\in\Sigma\) and all \(p'\in\cP\) with \(|p'-p|<1/T(p)\). Let \(D=\{w\in\CC^m:|w|<\rho(p)\}\) and \(\eta=\eta(p)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(|\nabla p(w)|\ge|w|^{\nu_0}/T(p)\) for \(w\in\overline D\).
\item With multiplicities \(p'\) has \(\nu_0\) critical points in \(\overline D\), and \(|p'|<\frac\eta8\) at these points. The sets \(p'=t\) with \(|t|\le\eta\) intersect the sphere \(\partial D\) transversally.
\item The set \(\{w\in D:|p'(w)|<\eta\}\) is contractible.
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(p_0\in\Sigma\), and let \((D_0,\eta_0)\) be a good pair for \(p_0\). Since \(\nabla p_0\ne0\) on \(\partial D_0\), the properties (b) and (c) with \(D_0\) and \(\eta_0\) are true for all \(p'\) close to \(p_0\); for (c) we use that with (b) the set in (c) changes only by a homeomorphism. We show that near \(p_0\) also (a) is true with \(D_0\) and one constant. For \(p\in\Sigma\) near \(p_0\) the point \(0\) is the only zero of \(\nabla p\) near \(0\), because its multiplicity is \(\nu_0\). So the algebras of the convergent power series in \(w\) modulo \(\partial_1p,\dots,\partial_mp\) have the same dimension \(\nu_0\) for all these \(p\). Since \(\Sigma\) is a reduced space, they are the fibres of a free module over the ring of the germs of holomorphic functions on \(\Sigma\) at \(p_0\). A monomial \(w^\kappa\) of degree \(\nu_0\) is \(0\) in every fibre. So it is \(0\) in the module, that is, \(w^\kappa\) is a combination of \(\partial_1p,\dots,\partial_mp\) with coefficients that are holomorphic in \((p,w)\) near \((p_0,0)\). This gives (a) near \(w=0\), and for the other \(w\in\overline D_0\) it is clear.

For \(p\in\Sigma\) let \(r(p)\) be the supremum of all \(r\in(0,1]\) for which there are \(\rho,\eta\in[r,1]\) such that (a), (b) and (c) are true with \(1/r\) in the place of \(T(p)\). By the theorem of Tarski and Seidenberg this is a semialgebraic function; for (c) we use Hardt's theorem, which shows that the set of the parameters \((p',\rho,\eta)\) for which the set in (c) is contractible is semialgebraic. We have seen that \(r\) is positive and that \(1/r\) is locally bounded. So \(1/r\) is tempered by \eqref{e:tempered}. We take \(T=2/r\), and we choose \(\rho(p),\eta(p)\ge\frac12r(p)\) as semialgebraic functions of \(p\).
\end{proof}

The lemma remains true if we enlarge \(T\). We will do this finitely many times without a new notation. Let \(B(p)=\{p'\in\cP:|p'-p|<1/T(p)\}\).

\subsection{The coefficients of the expansions}

Let \(p\in\Sigma\), \(D\) and \(\eta\) be as in the lemma. The sets \(X_t(p')=\{w\in D:p'(w)=t\}\) with \(p'\in B(p)\) and \(\frac\eta8\le|t|<\eta\) are the fibres of a locally trivial fibration. Let \(\cL_p\) be the vector space of all families \(\gamma\) of classes in \(H_{m-1}(X_t(p'),\CC)\) that are locally constant in \(p'\in B(p)\) and in \(t\), where \(t\) runs through the universal covering of the annulus. Since \(B(p)\) is a ball, such a family is determined by its value at one point. The families of integral classes form a lattice in \(\cL_p\). For a given \(p'\) the classes can be continued to all smaller \(|t|\) that are larger than the absolute values of the critical values of \(p'\) in \(D\). If two balls \(B(p_1)\) and \(B(p_2)\) have a point \(p'\) in common, then the two balls \(D\) of the lemma contain the same critical points of \(p'\), because their number is \(\nu_0\) in both cases. So for small \(|t|\) of this kind the inclusion of the smaller ball \(D\) into the larger one induces an isomorphism \(\cL_{p_1}\cong\cL_{p_2}\), by the argument with excision in Section~\ref{sec:polynomial}, and we identify these spaces.

Let \(\gamma\in\cL_p\), let \(h\) be a polynomial, and let \(I(t)=\int_{\gamma(t)}h\,dw/dp'\). This is a holomorphic function of \(p'\in B(p)\) and of \(t\) in the universal covering of the annulus. Let \(Z\) be the finite set of all \(\lambda\in[0,1)\) for which \(e^{2\pi i\lambda}\) is a root of unity whose degree is at most \(\nu_0\). The monodromy of the fibration is that of \(p\). Its eigenvalues are roots of unity, and they are zeros of a polynomial of degree \(\nu_0\) with integral coefficients. So there are unique functions \(I_{\lambda,j}\), holomorphic in the annulus, with
\begin{equation}\label{e:decomposition}
I(t)=\sum_{\lambda\in Z}\sum_{0\le j<\nu_0}t^\lambda(\log t)^jI_{\lambda,j}(t) .
\end{equation}
For \(\alpha\in Z+\ZZ\), \(\alpha=\lambda+k\), let \(a^h_{\alpha,j}(p',\gamma)\) be the coefficient of \(t^k\) in the Laurent series of \(I_{\lambda,j}\). It is linear in \(\gamma\), it is a holomorphic function of \(p'\), and it does not depend on the ball \(B(p)\) that contains \(p'\). If \(p'\in\Sigma\), then \(0\) is the only critical point of \(p'\) in \(\overline D\), and this is the coefficient in \eqref{e:expansion}; so it is \(0\) for \(\alpha\le-1\).

\begin{lemma}\label{lem:coefficients}
In the following \(h\) is a monomial, and \(-1<\alpha\le m\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(p\in\Sigma\) there is a basis \(e_1(p),\dots,e_{\nu_0}(p)\) of the lattice of the integral families in \(\cL_p\) such that \(|a^h_{\alpha,j}(p',e_k(p))|\le T(p)\) for all \(p'\in B(p)\). The set \(\Sigma\) is a finite union of connected semialgebraic sets on which the \(e_k(p)\) are locally constant in \(p\).
\item Let \(p\in\Sigma(\RR)\) and \(\gamma_p=\sum_kn_k(p)\,e_k(p)\). The integers \(n_k(p)\) are bounded. If \(p_1\in\Sigma(\RR)\cap B(p)\), then \(\gamma_{p_1}=\gamma_p\) in \(\cL_{p_1}=\cL_p\).
\item Let \(\chi\in C_c^\infty(\RR^m)\) be \(1\) near \(0\), with support in the unit ball. There is a number \(C\), which depends on the degree of \(h\), such that for all \(p\in\Sigma(\RR)\), \(0<\varrho\le[p]^{-C}\) and \(\tau\ge1\)
\begin{equation}\label{e:uniformexpansion}
\Bigl|\int e^{i\tau p(y)}h(y)\chi(y/\varrho)\,dy-\sum_{-1<\alpha\le m}\sum_ja^h_{\alpha,j}(p,\gamma_p)\,\Lambda_{\alpha,j}(\tau)\Bigr|\le C\varrho^{-C}\tau^{-m-1} ,
\end{equation}
where \(\Lambda_{\alpha,j}(\tau)=\int_0^{i\infty}e^{i\tau t}t^\alpha(\log t)^j\,dt\).
\end{enumerate}
\end{lemma}

The function \(\Lambda_{\alpha,j}(\tau)\) is \(\tau^{-\alpha-1}\) times a polynomial in \(\log\tau\) whose degree is exactly \(j\).

\begin{proof}
(a) We consider the sets \(X_t(p)\), \(p\in\Sigma\), with \(t=\frac12\eta(p)e^{i\vartheta}\), where \(\vartheta\) runs through a long bounded interval that begins at \(0\). After a semialgebraic parametrization of the circle this is a semialgebraic family with the parameters \((p,\vartheta)\). By Hardt's theorem the space of the parameters is a finite union of connected semialgebraic sets over which there are semialgebraic cycles that form bases of the groups \(H_{m-1}(X_t(p),\ZZ)\). Let \(e_1(p),\dots,e_{\nu_0}(p)\) be the elements of \(\cL_p\) that belong to the basis for \(\vartheta=0\). For fixed \(p\) the other bases are related to this one by integral matrices, and these are constant if \(p\) moves in a connected set and \(\vartheta\) stays in one of finitely many intervals whose end points depend continuously on \(p\). So only finitely many matrices occur, and it is enough to estimate the integrals over the cycles of all these bases.

Let \(\gamma(t)\) be such a cycle. The union of its continuations to the points \(t''\) with \(|t''-t|=\frac18\eta(p)\) is an \(m\)-dimensional cycle in the set \(\{w\in D:|p(w)-t|=\frac18\eta(p)\}\). Let \(\Gamma_1\) be a semialgebraic cycle in the closure of this set that is homologous to it. By Hardt's theorem and \eqref{e:volumes} we may assume that its volume is at most \(C\). If \(T(p)\) is large in comparison with \(1/\eta(p)\), then \(|p'-p|\le\frac1{16}\eta(p)\) on \(D\) for \(p'\in B(p)\). So \(|p'-t|\ge\frac1{16}\eta(p)\) on \(\Gamma_1\), and this is also true if we deform \(\Gamma_1\) into the corresponding cycle for \(p'\) along the segment from \(p\) to \(p'\). Hence by Cauchy's formula
\begin{equation}\label{e:tube}
\int_{\gamma(t)}\frac{h\,dw}{dp'}=\frac1{2\pi i}\int_{\Gamma_1}\frac{h\,dw}{p'-t}\qquad(p'\in B(p)) ,
\end{equation}
and this is at most \(C/\eta(p)\) with a number \(C\) that does not depend on \(h\), because \(|h|\le1\) on \(D\). The values \(I(te^{2\pi ik})\) for finitely many \(k\ge0\) determine the numbers \(t^\lambda I_{\lambda,j}(t)\) in \eqref{e:decomposition} by a system of linear equations whose determinant is not \(0\) and does not depend on \(t\), and whose coefficients are polynomials in \(\log t\). So these numbers are bounded by a tempered function for \(|t|=\frac12\eta(p)\), and the estimate follows from the formula for the coefficients of a Laurent series.

For (b) and (c) we take in \eqref{e:chain} a semialgebraic function \(\omega\) that has continuous derivatives of order \(m+3\) and is \(1\) at all points where \(\chi\ne1\). By Lemma~\ref{lem:geometry}(a) and Taylor's formula there is a number \(A\) such that for all \(p\in\Sigma(\RR)\), \(\sigma=[p]^{-A}\) and \(0<\varrho\le[p]^{-A}\) the chain \(\Gamma\) in \eqref{e:chain} is contained in \(\{w\in D:|p(w)|<\eta(p)\}\), and
\begin{equation}\label{e:quantitative}
\im p(\Phi(y))\ge\tfrac12\sigma\,\omega(y/\varrho)\,|\nabla p(y)|^2\ge c_1:=\varrho^A\quad\text{if }\omega(y/\varrho)=1 .
\end{equation}

(b) Let \(\varrho=[p]^{-A}\), let \(p_u=p+u(p_1-p)\), \(0\le u\le1\), and let \(\Gamma_u\) be the chain that we get with \(p_u\) in the place of \(p\) and the same \(\sigma\) and \(\varrho\). If \(T\) is large, then \(\im p_u\ge\frac12c_1\) on \(\partial\Gamma_u\), and the absolute values of \(p_u\) at its critical points in \(D\) are less than \(\frac14c_1\), because these points are close to \(0\) by Lemma~\ref{lem:geometry}(a). So \eqref{e:relative} is true for \(p_u\) and \(\frac12c_1\), and the classes that belong to \(\Gamma_u\) are locally constant in \(u\). For \(u=0\) and \(u=1\) they are \(\gamma_p\) and \(\gamma_{p_1}\). This proves the second statement. So the integers \(n_k\) are constant on the connected components of the intersections of \(\Sigma(\RR)\) with the sets in (a). There are only finitely many such components.

(c) \emph{From \(\RR^m\) to \(\Gamma\).} We have
\[
\int_\Gamma e^{i\tau p}h\,dw=\int_{|y|\le\varrho}e^{i\tau p(\Phi(y))}h(\Phi(y))\det\Phi'(y)\,dy .
\]
At the points with \(\chi(y/\varrho)\ne1\) we have \(\im p(\Phi(y))\ge c_1\). So the error is at most \(Ce^{-c_1\tau}\) if we insert the factor \(\chi(y/\varrho)\). The functions \(p\) and \(p\circ\Phi\) agree for \(|y|\le c\varrho\), and for \(|y|\ge\frac c2\varrho\) their gradients are at least \(\varrho^{A'}\) with some \(A'\), and their imaginary parts are not negative. After \(m+1\) integrations by parts there we see that the integral differs from \(\int e^{i\tau p}h\,\chi(y/\varrho)\,dy\) by at most \(C\varrho^{-C}\tau^{-m-1}\).

\emph{From \(\Gamma\) to the vanishing cycles.} By the definition of \(\gamma_p\) there is a chain \(\Gamma'\) in the set \(\im p\ge c_1\) such that \(\partial\Gamma-\partial\Gamma'\) is a cycle in \(X_{ic_1}(p)\) that represents \(\gamma_p(ic_1)\). By \eqref{e:volumes}, for the family with the parameters \((p,\varrho)\), we may assume that its volume is at most \(C\). So the integral of \(e^{i\tau p}h\,dw\) over \(\Gamma'\) is \(O(e^{-c_1\tau})\). The integral over \(\Gamma-\Gamma'\) depends only on the boundary, because the form is closed and \(\{w\in D:|p(w)|<\eta\}\) is contractible. It is equal to the integral of \(e^{i\tau t}I(t)\) over the segment from \(0\) to \(ic_1\), where \(I\) is the function in \eqref{e:expansion} for \(\gamma=\gamma_p\); compare \cite[Lemma~11.2]{AGV88}.

\emph{The remainder.} We may assume that \(c_1\le\frac14\eta(p)\). As in the proof of (a) we see from Cauchy's estimates that the sum of the terms in \eqref{e:expansion} with \(\alpha>m\) is at most \(C\varrho^{-C}|t|^{m+c}\) for \(|t|\le c_1\), where \(c>0\) depends only on \(Z\). So their contribution is at most \(C\varrho^{-C}\tau^{-m-1}\). In the other terms we replace the segment by the half-line from \(0\) to \(i\infty\). The error is at most \(C\varrho^{-C}e^{-c_1\tau/2}\).
\end{proof}

\section{Formal curves of critical points}\label{sec:formal}

\begin{lemma}\label{lem:formal}
Let \(\fa\) be an ideal of \(\cO=\RR[[x_1,\dots,x_n]]\) whose real radical \(\fr\) is not \(\cO\), let \(\fp\) be a minimal prime ideal of \(\fr\), let \(m\) be the height of \(\fp\), and let \(d=n-m\). After a linear change of the coordinates there are \(f_1,\dots,f_m\in\fp\) and \(q,q'\in\cO\setminus\fp\) with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The determinant \(\Delta\) of the matrix \((\partial f_i/\partial x_{d+j})_{i,j\le m}\) does not belong to \(\fp\), and \(q\,\fp\subseteq(f_1,\dots,f_m)\).
\item There are an even number \(L\ge2\) and \(b_{ij}\in\cO\) with \((q'f_i)^L+\sum_jb_{ij}^2\in\fa\) for all \(i\le m\).
\item For every \(\Xi\in\cO\setminus\fp\) there are power series \(\xi_1,\dots,\xi_n\in\RR[[\eps]]\) without constant terms such that \(u(\xi(\eps))=0\) for all \(u\in\fp\) and \(\Xi(\xi(\eps))\ne0\).
\end{enumerate}
\end{lemma}

\begin{proof}
After a linear change of the coordinates \(\cO/\fp\) is a finite module over \(\cO_d=\RR[[x_1,\dots,x_d]]\). Let \(Q_i\in\cO_d[X]\) be the minimal polynomial of \(x_{d+i}\) modulo \(\fp\), and let \(f_i=Q_i(x_{d+i})\). The matrix in (a) is diagonal, and its determinant is not in \(\fp\), because the zeros of \(Q_i\) are simple. If \(\sum c_if_i\in\fp^2\cO_\fp\), then we see by differentiation with respect to \(x_{d+j}\) that \(c_j\in\fp\cO_\fp\). So the \(f_i\) are linearly independent in \(\fp\cO_\fp/\fp^2\cO_\fp\). The dimension of this space is \(m\), because \(\cO_\fp\) is a regular ring. By Nakayama's lemma the \(f_i\) generate \(\fp\cO_\fp\), and this gives \(q\).

The ideal \(\fr\) is the intersection of its minimal prime ideals, and there is a \(q'\notin\fp\) that belongs to all the others. So \(q'f_i\in\fr\), and (b) is the definition of the real radical; we can take the same \(L\) for all \(i\).

(c) Since \(\fr\) is real, \(\fp\) is real \cite[Lemme~1.1]{Ris76}: if a sum of squares belongs to \(\fp\), then so do its terms. So the field \(\mathcal K\) of fractions of \(\cO/\fp\) can be ordered. We choose an order. Let \(\zeta\in\cO/\fp\) generate \(\mathcal K\) over the field of fractions of \(\cO_d\), let \(Q\) be its minimal polynomial, and let \(\Delta_1\in\cO_d\) be the discriminant of \(Q\). By Sturm's theorem the number of zeros of \(Q\) in the real closure of \(\mathcal K\) is determined by the signs of finitely many elements of \(\cO_d\). By a theorem of Merrien \cite{Mer73}, which we take from \cite[Th\'eor\`eme~2.8]{Ris76}, there is a homomorphism \(\cO_d\to\RR[[t]]\) that preserves these signs and those of \(\Delta_1\) and of the norm of \(\Xi\), for the order of \(\RR[[t]]\) with \(t>0\). So the image of \(Q\) has a zero in the real closure of \(\RR((t))\), that is, in \(\RR((t^{1/k}))\) for some \(k\). Since \(\Delta_1\cdot(\cO/\fp)\subseteq\cO_d[\zeta]\), the homomorphism extends to \(\cO/\fp\), with values in \(\RR[[t^{1/k}]]\) because \(\cO/\fp\) is finite over \(\cO_d\). The image of \(\Xi\) is not \(0\), because the image of its norm is not \(0\). We set \(\eps=t^{1/k}\), and we let \(\xi_i\) be the image of \(x_i\). For \(c\in\RR\), \(c\ne0\), the element \(x_i-c\) is a unit, and hence \(\xi_i-c\) is a unit. So the \(\xi_i\) have no constant terms, and the homomorphism is \(u\mapsto u(\xi(\eps))\).
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}

Let \(x_0=0\) and \(g(0)=0\). If \(d\ge1\), then Theorem~\ref{thm:main} follows from Theorem~\ref{thm:dimension} with \(N=\frac n2\). If \(d=0\), then Theorem~\ref{thm:dimension} follows from Theorem~\ref{thm:main}. So we prove Theorem~\ref{thm:main} for \(d=0\) and Theorem~\ref{thm:dimension} for \(d\ge1\).

\subsection{The case \texorpdfstring{\(d=0\)}{d=0}}

If \(d=0\), then \(\fr\) is the maximal ideal of \(\cO\). So there are an even number \(L\ge2\) and \(b_{ij}\in\cO\) with \(x_i^L+\sum_jb_{ij}^2\in\fa\) for all \(i\le n\). It follows that \(|\nabla g(x)|\ge c|x|^L\) near \(0\). Suppose that \(\tau^{n/2}I_\varphi(\tau)\to0\) for all test functions \(\varphi(x)=\varphi_1(x_1)\cdots\varphi_n(x_n)\) with support near \(0\). We may assume that \(n\ge2\), because the function \(g+v^2\) of \(n+1\) variables has the same properties.

Let \(l\) be an integer, and let \(p\) be the sum of the Taylor polynomial of degree \(l\) of \(g\) at \(0\) and of \(\sum_j\beta_jx_j^{l+1}\) with real numbers \(\beta_j\) for which \(\nabla p\) has only finitely many zeros in \(\CC^n\). Almost all \((\beta_1,\dots,\beta_n)\) have this property; the proof is the same as in Step~2 below. Let \(h\) be a monomial, and let \(\chi\) be a product of test functions of one variable, with support in the unit ball and with \(\chi=1\) near \(0\). We show that for large \(l\) and small \(\varrho>0\)
\begin{equation}\label{e:isolated}
\int\bigl(e^{i\tau g(x)}-e^{i\tau p(x)}\bigr)\,h(x)\,\chi(x/\varrho)\,dx=O(\tau^{-n}) .
\end{equation}
Let \(g_u=p+u(g-p)\), \(0\le u\le1\). If \(l>L\) and if \(\varrho\) is small, then \(|\nabla g_u(x)|\ge\frac c2|x|^L\) for \(|x|\le\varrho\). The derivative of the integral of \(e^{i\tau g_u}h\,\chi(x/\varrho)\) with respect to \(u\) is the integral of \(i\tau e^{i\tau g_u}a\) with \(a=(g-p)\,h\,\chi(x/\varrho)\). We integrate by parts \(n+1\) times with the vector field \(|\nabla g_u|^{-2}\nabla g_u\). Its derivatives of order \(k\) are \(O(|x|^{-L(k+1)})\), and those of \(a\) are \(O(|x|^{l+1-Lk})\). So each integration by parts gives a factor \(\tau^{-1}\) and lowers the exponent \(l+1\) by \(2L\). If \(l+1\ge2L(n+1)\), then the last integrand is bounded uniformly in \(u\), and we get \eqref{e:isolated}.

Let \(\nu\) be the multiplicity of the zero \(0\) of \(\nabla p\). We use Lemma~\ref{lem:coefficients}(c) for the polynomial \(p\), with \(m=n\) and \(\nu_0=\nu\). By our assumption and \eqref{e:isolated} the integral of \(e^{i\tau p}h\,\chi(x/\varrho)\) is \(o(\tau^{-n/2})\). The functions \(\Lambda_{\alpha,j}\) with slow \(\alpha\) have different orders of growth, and none of them is \(o(\tau^{-n/2})\). All other terms of the expansion are \(o(\tau^{-n/2})\). Hence \(a^h_{\alpha,j}(p,\gamma_p)=0\) for all slow \(\alpha\), all \(j\) and all monomials \(h\). This contradicts Proposition~\ref{prop:onepolynomial}.

\subsection{The case \texorpdfstring{\(d\ge1\)}{d>0}}

Let \(d\ge1\), and let \(\fp\) be a minimal prime ideal of \(\fr\) for which the dimension of \(\cO/\fp\) is \(d\). Its height is \(m=n-d\). Suppose that Theorem~\ref{thm:dimension} is not true for some \(N>\frac m2\). Then we have \eqref{e:uniform} for a closed ball \(K\) with the centre \(0\), and we may assume that \(N=\frac m2+\delta\) with \(0<\delta<1\).

We may also assume that \(m\ge2\), because we can add squares of new variables to \(g\). For if \(f\in C_c^\infty((-1,1))\), then \(|\int e^{i\tau v^2}f(v)\,dv|\le C\tau^{-1/2}\sup(|f|+|f''|)\). So \eqref{e:uniform} is true for the function \(g+v^2\) with \(N+\frac12\) and \(k_0+2\) in the place of \(N\) and \(k_0\), and \(\fp\) is replaced by the ideal that is generated by \(\fp\) and \(v\), whose height is \(m+1\).

Let \(s>0\) be small. By \(A,A_1,A_2,\dots\) we denote positive numbers that do not depend on \(s\) and \(\tau\); \(A\) can change from line to line. As usual \(O(s^\infty)\) means \(O(s^k)\) for all \(k\). By Borel's theorem every element of \(\cO\) is the Taylor series of a smooth function. We choose such a function for every element that we use and denote it by the same letter; for \(\partial_jg\) it is this derivative itself. A relation between elements of \(\cO\) is then true for the functions up to a function that vanishes at \(0\) of infinite order.

\emph{Step 1: coordinates.} Let \(f_i\), \(q\), \(q'\), \(\Delta\), \(L\) and \(b_{ij}\) be as in Lemma~\ref{lem:formal}. Let \(\Xi\in\cO\setminus\fp\) be a product of finitely many elements, among them \(\Delta\), \(q\), \(q'\) and one more element that we choose in Step~2. Let \(\xi(\eps)\) be the formal curve in (c) of the lemma, and let \(\xi(s)\) be a smooth curve with this Taylor series. Then \(u(\xi(s))=O(s^\infty)\) for \(u\in\fp\), and \(|\Xi(\xi(s))|\ge s^{A_1}\). By the theorem on the inverse function
\[
y_i=f_i(x)\quad(1\le i\le m),\qquad z_j=x_j-\xi_j(s)\quad(1\le j\le d)
\]
are coordinates near \(\xi(s)\) that take all values with \(|y|<s^{A_2}\) and \(|z|<s^{A_2}\). There \(|\Xi|\ge\frac12s^{A_1}\), and the derivatives of \(x\) with respect to \((y,z)\) are \(O(s^{-A})\), where \(A\) depends on their order. If \(u\in\fp\), then \(qu\in(f_1,\dots,f_m)\), and since \(x=O(s)\) and \(|q|\ge cs^{A_1}\), it follows that
\begin{equation}\label{e:flat}
\text{\(u\) and all its derivatives with respect to \(z\) are \(O(s^\infty)\) for \(y=0\), \(|z|<s^{A_2}\).}
\end{equation}
Let \(G_s(y,z)=g(x)\). We can use \eqref{e:flat} for \(u=\partial_jg\). Moreover, the derivative of \(g(\xi(s))\) with respect to \(s\) is \(O(s^\infty)\), and so is \(g(\xi(s))\). Hence \(G_s(0,z)\) and \(\nabla G_s(0,z)\) are \(O(s^\infty)\). From (b) of the lemma we get
\begin{equation}\label{e:gradient}
|\nabla G_s(y,z)|\ge s^{A_3}|y|^L-O(s^\infty) .
\end{equation}

\emph{Step 2: polynomials.} We choose \(\theta>0\) with \(2\theta(L+1)<1\) and \(\theta k_0<\frac\delta2\), and an integer \(l>L\) with \(\theta(l+1)\ge m+2\). Let \(\beta(w)=\sum_{j\le m}\beta_jw_j^{l+1}\) with real numbers \(\beta_j\), and let \(P_{s,z}(y)\) be the sum of \(\beta(y)\) and of the terms of degree \(2\) to \(l\) in the Taylor polynomial of \(y\mapsto G_s(y,z)\) at \(0\). This is an element of \(\cP(\RR)\) in the notation of Section~\ref{sec:families}. By the chain rule the coefficients of \(P_{s,z}\) are the values at the point \(x\) with \(y=0\) of certain elements \(u_\kappa\in\cO[1/\Delta]\), which depend only on \(g\) and \(f_1,\dots,f_m\). Let \(P_{\mathcal K}\) be the polynomial of this form whose coefficients are the images of the \(u_\kappa\) in the field \(\mathcal K\) of fractions of \(\cO/\fp\).

For almost all \((\beta_1,\dots,\beta_m)\in\RR^m\) the gradient of \(P_{\mathcal K}\) has only finitely many zeros in the algebraic closure of \(\mathcal K\). For let \(w\) be a zero, and let \(J\) be the set of all \(j\) with \(w_j=0\). For \(j\notin J\) the number \(\beta_j\) is determined by \(w\). So for every \(J\) the set of all these pairs \((w,\beta)\) has at most the dimension \((m-|J|)+|J|=m\), and for all \(\beta\) outside a proper algebraic set it contains only finitely many pairs with this \(\beta\). The real points of a proper algebraic set form a set of measure \(0\). We fix such a \(\beta\). Let \(\nu_0\) be the multiplicity of the zero \(0\) of \(\nabla P_{\mathcal K}\). For this number we use the notation \(\Sigma\), \(F\), \(S\), \([p]\) of Section~\ref{sec:families}. Then \(F(P_{\mathcal K})=0\) and \(S(P_{\mathcal K})\ne0\). A component of \(S(P_{\mathcal K})\) that is not \(0\) is the image of \(v/\Delta^k\) with some \(v\in\cO\setminus\fp\), and we take \(v\) as the last factor of \(\Xi\). By \eqref{e:flat}
\[
|P_{s,z}|\le s^{-A},\qquad F(P_{s,z})=O(s^\infty),\qquad|S(P_{s,z})|\ge s^A\qquad(|z|<s^{A_2}) .
\]
For \(R\ge1\) the infimum of \(|F|\) over all points of \(\cP(\RR)\) with \(|P|\le R\) whose distance from the real zeros of \(F\) is at least \(1/R\) is at least \(cR^{-C}\), because it is a positive semialgebraic function of \(R\). So there are \(p_{s,z}\in\cP(\RR)\) with \(F(p_{s,z})=0\) and \(|P_{s,z}-p_{s,z}|=O(s^\infty)\). Then
\begin{equation}\label{e:psz}
p_{s,z}\in\Sigma(\RR),\qquad[p_{s,z}]\le s^{-A_4}\qquad(|z|<s^{A_2}) .
\end{equation}
We can choose \(p_{s,z}\) as a semialgebraic function of \(P_{s,z}\), so that it is a measurable function of \(z\).

\emph{Step 3: the estimate for the polynomials.} Let \(\chi\in C_c^\infty(\RR^m)\) be \(1\) near \(0\) and \(\psi\in C_c^\infty(\RR^d)\) with \(\int\psi\,dz=1\), both with supports in the unit balls, and let \(h\) be a monomial in \(y\). Let \(A_5\) be large. We show: for every \(B\ge A_5\) there are \(A(B)\) and \(a_0(B)\) such that for all \(a\ge a_0(B)\), all small \(s\), depending on \(a\) and \(B\), and all \(\tau\) with \(s^{-a}\le\tau\le s^{-a-1}\)
\begin{equation}\label{e:decay}
\Bigl|s^{-Bd}\iint e^{i\tau p_{s,z}(y)}\,h(y)\,\chi(s^{-A_5}y)\,\psi(s^{-B}z)\,dy\,dz\Bigr|\le s^{-A(B)}\,\tau^{-(m+\delta)/2} .
\end{equation}
First we take \(G_s(y,z)\) and \(\chi(\tau^\theta y)\) in the place of \(p_{s,z}(y)\) and \(\chi(s^{-A_5}y)\). The function \(h(y)\chi(\tau^\theta y)\psi(s^{-B}z)\), multiplied by the Jacobian determinant of the coordinates, has as a function of \(x\) a norm \(\|\cdot\|_{k_0}\le s^{-A(B)}\tau^{\theta k_0}\), and its support is contained in \(K\) if \(a\) and \(B\) are large. So by \eqref{e:uniform} this integral is at most \(s^{-A(B)}\tau^{-N+\theta k_0}\), and \(N-\theta k_0>\frac{m+\delta}2\).

On the support of \(\chi(\tau^\theta y)\) we have \(\tau|G_s-P_{s,z}|\le s^{-A}\tau^{1-\theta(l+1)}+\tau\,O(s^\infty)\le s^{-A}\tau^{-m-1}\). So we can replace \(G_s\) by \(P_{s,z}\). On the support of \(\chi(s^{-A_5}y)-\chi(\tau^\theta y)\) we have \(c\tau^{-\theta}\le|y|\le s^{A_5}\). If \(A_5\) is large, then by \eqref{e:gradient} \(|\nabla P_{s,z}|\ge\frac12s^{A_3}|y|^L\) there, where the gradient is taken with respect to \(y\) and \(z\), because the gradient of \(G_s-P_{s,z}\) is at most \(s^{-A}|y|^l+O(s^\infty)\). Every integration by parts there gives a factor \(s^{-A(B)}\tau^{-1+2\theta(L+1)}\). For \(a\ge a_0(B)\) this is at most a negative power of \(\tau\). So after sufficiently many of them we see that this part of the integral is at most \(\tau^{-m-1}\). Finally we replace \(P_{s,z}\) by \(p_{s,z}\). The error is \(\tau\,O(s^\infty)\le\tau^{-m-1}\) for small \(s\).

\emph{Step 4: a neighbourhood of the formal family.} Let \(\hat p\) be the polynomial with the coefficients \(u_\kappa(\xi(\eps))\in\RR((\eps))\). By the choice of \(\Xi\) we have \(F(\hat p)=0\) and \(S(\hat p)\ne0\). The point with \(y=0\), \(z=0\) differs from \(\xi(s)\) by \(O(s^\infty)\). So \(p_{s,0}\) has for \(s\to0\) the asymptotic expansion \(\hat p(s)\). For a number \(k\in\mathbb N\) we write \(\hat p=\hat p_k+\eps^{k+1}\hat r\), where the coefficients of \(\hat p_k\) are Laurent polynomials of degree at most \(k\) and \(\hat r\in\RR[[\eps]]^M\). Let \(\pi(\eps,r)=\hat p_k(\eps)+\eps^{k+1}r\) for \(\eps\in\CC\setminus\{0\}\) and \(r\in\CC^M\).

Since \(S(\hat p)\) has a finite order, there is an \(A\) that does not depend on \(k\) such that \(|\hat p_k(\eps)|\le|\eps|^{-A}\), \(|S(\hat p_k(\eps))|\ge|\eps|^A\) and \(|F(\hat p_k(\eps))|\le|\eps|^{k-A}\) for large \(k\) and small \(|\eps|\). As in Step~2 we find a point \(p_\eps\in\Sigma\) near \(\hat p_k(\eps)\) that depends semialgebraically on \(\eps\). It is real if \(\eps\) is real. We have \([p_\eps]\le|\eps|^{-A_6}\), and hence \(T(p_\eps)\le|\eps|^{-A_7}\), where \(A_6\) and \(A_7\) do not depend on \(k\), and \(|p_\eps-\hat p_k(\eps)|\le|\eps|^{A_7+1}\) if \(k\) is large. We fix such a number \(k>A_7\). With \(r_0=1+|\hat r(0)|\) there is an \(\eps_0>0\) such that
\[
\pi(\eps,r)\in B(p_\eps)\qquad\text{for all \((\eps,r)\) in }\Omega=\{0<|\eps|<\eps_0,\ |r|<r_0\} .
\]
So the spaces \(\cL_{p_\eps}\) form a local system over \(\Omega\). Let \(\gamma\) be a family that is locally constant on the universal covering of \(\Omega\). The functions \(a^h_{\alpha,j}(\pi(\eps,r),\gamma)\) are holomorphic there. If \(\eps_0\) is small, then \(\{0<|\eps|<\eps_0\}\) is a finite union of connected semialgebraic sets on each of which \(p_\eps\) is continuous and stays in one of the sets of Lemma~\ref{lem:coefficients}(a). So for bounded \(\arg\eps\) the coefficients of \(\gamma\) with respect to the bases \(e_k(p_\eps)\) are bounded, and the functions are \(O(|\eps|^{-A})\). If \(\eps\) runs around \(0\), then \(\gamma\) is changed by a linear map of a space of finite dimension. Hence there is a finite sum
\begin{equation}\label{e:doubleexpansion}
a^h_{\alpha,j}(\pi(\eps,r),\gamma)=\sum_{\lambda,i}\eps^\lambda(\log\eps)^i\,\Psi^h_{\alpha,j,\lambda,i}(\eps,r)
\end{equation}
with numbers \(\lambda\in\CC\) that are different modulo \(\ZZ\) and with functions \(\Psi\) that are holomorphic for \(|\eps|<\eps_0\), \(|r|<r_0\).

For real \(\eps\) between \(0\) and \(\eps_0\) we have \(p_{\eps'}\in B(p_\eps)\) if \(\eps'\) is close to \(\eps\), because \(|p_{\eps'}-p_\eps|\le|\eps'|^{A_7+1}+|\hat p_k(\eps')-\hat p_k(\eps)|+|\eps|^{A_7+1}\). So by Lemma~\ref{lem:coefficients}(b) the classes \(\gamma_{p_\eps}\) belong to one family \(\gamma\) of this kind, and \(\gamma_{p'}=\gamma\) for all \(p'\in\Sigma(\RR)\) of the form \(p'=\pi(\eps,r)\) with real \(r\), \(|r|<r_0\). From now on \(\gamma\) is this family.

\emph{Step 5: the slow terms are \(O(s^\infty)\).} We define \(r(s,z)\) by \(p_{s,z}=\pi(s,r(s,z))\). Then \(r(s,0)\) has the asymptotic expansion \(\hat r(s)\), and \(|r(s,z)-r(s,0)|\le s^{-A}|z|+O(s^\infty)\). So if \(B\) is large, then \(|r(s,z)|<r_0-\frac12\) for \(|z|\le s^B\), and by Cauchy's estimates
\begin{equation}\label{e:difference}
|a^h_{\alpha,j}(p_{s,z},\gamma)-a^h_{\alpha,j}(p_{s,0},\gamma)|\le s^{B-A_8}\qquad(|z|\le s^B) .
\end{equation}
Let \(\bar a_{\alpha,j}=s^{-Bd}\int a^h_{\alpha,j}(p_{s,z},\gamma)\,\psi(s^{-B}z)\,dz\). If \(A_5\) is large, then we can use Lemma~\ref{lem:coefficients}(c) for \(p_{s,z}\) and \(\varrho=s^{A_5}\). With \eqref{e:decay} we get
\[
\Bigl|\sum_{-1<\alpha\le m}\sum_j\bar a_{\alpha,j}\,\Lambda_{\alpha,j}(\tau)\Bigr|\le2s^{-A(B)}\,\tau^{-(m+\delta)/2}\qquad(s^{-a}\le\tau\le s^{-a-1}) .
\]
We take \(\tau=2^is^{-a}\) for finitely many integers \(i\ge0\) and solve these relations for the numbers \(s^{a(\alpha+1)}\bar a_{\alpha,j}\). The functions \(2^{-i(\alpha+1)}i^j\) of \(i\) are linearly independent, so we lose only a power of \(\log\frac1s\). For \(\alpha\le\frac m2-1\) this gives \(|\bar a_{\alpha,j}|\le s^{a\delta/2-A(B)}(\log\frac1s)^A\), and by \eqref{e:difference}
\[
|a^h_{\alpha,j}(p_{s,0},\gamma)|\le s^{a\delta/2-A(B)}\bigl(\log\tfrac1s\bigr)^A+s^{B-A_8} .
\]
Here we can first choose \(B\) and then \(a\) as large as we like. So \(a^h_{\alpha,j}(p_{s,0},\gamma)=O(s^\infty)\) for all slow \(\alpha\), all \(j\) and all monomials \(h\).

\emph{Step 6: the contradiction.} We insert \(\eps=s\) and \(r=r(s,0)\) into \eqref{e:doubleexpansion}. For slow \(\alpha\) the sum is \(O(s^\infty)\). The functions \(\Psi^h_{\alpha,j,\lambda,i}(s,r(s,0))\) have asymptotic expansions in powers of \(s\). Since the numbers \(\lambda\) are different modulo \(\ZZ\), the expansions of different summands in \eqref{e:doubleexpansion} never contain the same function \(s^{\lambda+k}(\log s)^i\), \(k\in\ZZ\), and so they cannot cancel each other. Hence all of them are \(0\), that is, \(\Psi^h_{\alpha,j,\lambda,i}(s,r(s,0))=O(s^\infty)\) for slow \(\alpha\). Let \(E(\eps,r)\) be the sum of the numbers \(|\Psi^h_{\alpha,j,\lambda,i}(\eps,r)|^2\) over all slow \(\alpha\), all \(j,\lambda,i\) and all monomials \(h\) of degree less than \(m(\nu_0+1)\), and of \(|\eps^AF(\pi(\eps,r))|^2\), where \(A\) is an integer for which \(\eps^AF(\pi(\eps,r))\) is a polynomial. For real \((\eps,r)\) with \(|\eps|<\eps_0\) and \(|r|<r_0\) this is a real analytic function, and \(E(s,r(s,0))=O(s^\infty)\) because \(F(p_{s,0})=0\). Since \(r(s,0)\to\hat r(0)\), \(E\) is \(0\) at the point \((0,\hat r(0))\), and by \L ojasiewicz's inequality near this point \cite{Loj59} the distance of \((s,r(s,0))\) from the set of the zeros of \(E\) is \(O(s^\infty)\) too. So \(E\) has a zero \((\eps_1,r_1)\) with \(\frac s2<\eps_1<2s\) and \(|r_1|<r_0\). Let \(p_1=\pi(\eps_1,r_1)\in\cP(\RR)\). Then \(F(p_1)=0\), that is, \(\nu(p_1)\ge\nu_0\). Since \(p_1\in B(p_{\eps_1})\), we have \(\nu(p_1)\le\nu_0\) by Lemma~\ref{lem:geometry}(b). So \(p_1\in\Sigma(\RR)\) and \(\gamma_{p_1}=\gamma\). By \eqref{e:doubleexpansion} \(a^h_{\alpha,j}(p_1,\gamma_{p_1})=0\) for all slow \(\alpha\), all \(j\) and all monomials \(h\) of degree less than \(m(\nu_0+1)\). This contradicts Proposition~\ref{prop:onepolynomial}. \qed

\section{Maps that allow the pull-back of all distributions}\label{sec:pullback}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:pullback}}]
Suppose that \(f'(x_0)\) is not surjective. Let \(\eta\) be a unit vector that is orthogonal to the range of \(f'(x_0)\), and let \(g=\langle\eta,f\rangle\). Then \(\nabla g(x_0)=0\). Let \(N>\frac n2\). By Theorem~\ref{thm:main} there are \(\varphi\in C_c^\infty(X)\) and numbers \(\tau_j\to\infty\) with \(\tau_j^N|I_\varphi(\tau_j)|\to\infty\).

(a) Let \(\psi\in C_c^\infty(Y)\) be \(1\) on the compact set \(f(\supp\varphi)\), and let \(u_j(y)=\tau_j^N\,\psi(y)\,e^{i\tau_j\langle\eta,y\rangle}\). Then \(u_j\to0\) in \(\cD'(Y)\), because the Fourier transforms of test functions are rapidly decreasing. But \(\int(u_j\circ f)\,\varphi\,dx=\tau_j^N\,I_\varphi(\tau_j)\) does not converge to \(0\).

(b) Let \(\varphi\) be the function in Theorem~\ref{thm:main}. If the image of \(\varphi\,dx\) has a density \(\Theta\) with continuous derivatives of order \(k\), then \(I_\varphi(\tau)=\int e^{i\tau\langle\eta,y\rangle}\,\Theta(y)\,dy\). After \(k\) integrations by parts we see from the lemma of Riemann and Lebesgue that \(\tau^kI_\varphi(\tau)\to0\). This is a contradiction, because \(k\ge\frac n2\).
\end{proof}

For \(m\ge n\) there is an elementary proof that (a) implies the statement. Let \(l=\rank f'(x_0)<m\). In the \(l\) directions of the range of \(f'(x_0)\) we have \(f(x)-f(x_0)=O(|x-x_0|)\), and in the \(m-l\) directions that are orthogonal to it \(f(x)-f(x_0)=O(|x-x_0|^2)\). So for small \(r>0\) there is \(v_r\in C_c^\infty(Y)\) with \(0\le v_r\le1\) and \(\int v_r\,dy\le Cr^{2m-l}\) such that \(v_r(f(x))=1\) for \(|x-x_0|<r\). Since \(2m-l>m\ge n\), the functions \(r^{-n}v_r\) converge to \(0\) in \(L^1\), and hence in \(\cD'(Y)\), for \(r\to0\). But \(\int r^{-n}(v_r\circ f)\,\varphi\,dx\) is at least a positive constant if \(\varphi\ge0\) and \(\varphi=1\) near \(x_0\).

\end{document}